\documentclass[reqno, 11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype,xcolor,xurl,enumerate}
\usepackage{capt-of}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{needspace}
\usepackage[normalem]{ulem}

\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\dd}{\,d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title[The Br\"uck conjecture]
{The Br\"uck conjecture and the growth of entire
solutions of a differential equation}
\date{\today}

\author[P.~Fang]{Pengcheng Fang}
\address{School of Mathematics, Shanghai University of Finance and Economics, Shanghai 200433, P. R. China}
\email{fpc426853@gmail.com}

\author[T.~Hu]{Tao Hu}
\address{Department of Information, Risk, and Operations Management, McCombs School of Business, The University of Texas at Austin, Austin, TX 78712, USA}
\email{tao\_hu@utexas.edu}

\author[Y.~Li]{Yanyang Li}
\address{School of Mathematics, Southeast University, Nanjing 211189, P. R. China}
\email{liyanyang1219@gmail.com}

\author[Q.~Tang]{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P. R. China}
\email{tangquanyu827@gmail.com}

\author[H.~Zhang]{Haiqi Zhang}
\address{School of Mathematics, Shandong University, Jinan 250100, P.~R.~China}
\email{ZHQAQ2024@outlook.com}

\begin{document}

\begin{abstract}
Br\"uck conjectured that if a nonconstant entire function $f$ of
finite hyper-order not equal to a positive integer shares a finite
value $a$ counting multiplicities with its derivative, then
$f'-a=c(f-a)$ for some nonzero constant $c$.
We prove this conjecture.
\end{abstract}

\maketitle

\section{Introduction}

Two entire functions $f$ and $g$ are said to share a value
$a\in\C$ counting multiplicities (CM) if neither $f-a$ nor
$g-a$ is identically zero and their zeros coincide with
identical multiplicities.
The relation between an entire function and its derivative provides
a natural setting for such questions. Rubel and
Yang~\cite{RubelYang1977} proved that a nonconstant entire function
which shares two distinct finite values CM with its derivative
must coincide with that derivative.
Mues and Steinmetz~\cite{MuesSteinmetz1979} subsequently removed
the multiplicity assumption from this two-value theorem.
A single shared value allows
more possibilities, and the growth of the function becomes relevant.

For an entire function $u$ and $r>0$, put
\[
 M(r,u)=\max_{|z|=r}|u(z)|,\qquad
 T(r,u)=\frac{1}{2\pi}\int_0^{2\pi}
               \log^+|u(re^{i\theta})|\dd\theta,
\]
where $\log^+t=\max\{\log t,0\}$ for $t>0$ and $\log^+0=0$.
The order and hyper-order of a nonconstant entire function are
\[
 \rho(u)=\limsup_{r\to\infty}
              \frac{\log\log M(r,u)}{\log r},
 \qquad
 \rho_2(u)=\limsup_{r\to\infty}
              \frac{\log\log T(r,u)}{\log r}.
\]
The logarithms in these limits are defined for all sufficiently
large $r$. We use $\N=\{1,2,3,\ldots\}$.

In 1996, Br\"uck~\cite{Bruck1996} proposed the following conjecture.

\begin{conjecture}\label{conj:bruck}
Let $f$ be a nonconstant entire function with
$\rho_2(f)<\infty$ and $\rho_2(f)\notin\N$.
If $f$ and $f'$ share a finite value $a$ CM, then
\[
 f'-a=c(f-a)
\]
for some constant $c\ne0$.
\end{conjecture}

Br\"uck proved the case $a=0$ in the original paper.
Gundersen and Yang~\cite{GundersenYang1998} established the
conjecture for functions of finite order.
Chen and Shon~\cite{ChenShon2004} treated hyper-order less than
$1/2$, and Cao~\cite{Cao2016} obtained the endpoint $1/2$.
G.~Zhang~\cite{Zhang2017} reported a proof for hyper-order less
than one in a preprint. Lahiri and Das~\cite[Theorem~5]{LahiriDas2021}
treated polynomial sharing with higher derivatives for functions
of finite hyper-order and lower hyper-order less than $1/2$.
Related results for linear differential polynomials were obtained
by Chen, Gao, and Zhang~\cite{ChenGaoZhang2018}. Dida and
El Farissi~\cite{DidaElFarissi2024} proved the conjecture for
entire functions satisfying second-order linear differential
equations with meromorphic coefficients of finite order.

Lahiri's 2025 conference survey abstract~\cite{LahiriRMS2025}
describes the conjecture as still open in full generality.
We prove Conjecture~\ref{conj:bruck} in its stated generality.

\begin{theorem}\label{thm:sharing}
Let $f$ be a nonconstant entire function, and suppose that $f$
and $f'$ share a finite value $a$ CM. If
\[
 \rho_2(f)<\infty,\qquad \rho_2(f)\notin\N,
\]
then there is a constant $c\ne0$ such that $f'-a=c(f-a)$.
\end{theorem}

The common zero multiplicities imply that
$(f'-a)/(f-a)$ extends to a zero-free entire function, and hence
equals $e^h$ for an entire function $h$.
When $a\ne0$, the substitution $y=(f-a)/a$ gives
\begin{equation}\label{eq:ode}
 y'=e^h y+1.
\end{equation}
The connection between \eqref{eq:ode} and the conjecture was studied
by Yang~\cite{Yang1999,Yang2000,Yang2005},
Li and Gao~\cite{LiGao2008}, and Cao~\cite{Cao2009,Cao2016}.
Lahiri's survey~\cite[Section~3]{Lahiri2020} discusses
\eqref{eq:ode} in the treatment of the finite-order case.
Yang asked whether every entire solution of \eqref{eq:ode},
for nonconstant entire $h$, must have positive integer or infinite
hyper-order. He established this conclusion with at most one
possible exception, as recorded in \cite[Section~1]{Cao2009}.
We determine the hyper-order of each nonconstant entire solution.

\begin{theorem}\label{thm:classification}
Let $h$ be entire, and let $y$ be a nonconstant entire solution of
\eqref{eq:ode}. Then
\[
 \rho_2(y)=
 \begin{cases}
  0, & \text{if $h$ is constant},\\
  \deg h, & \text{if $h$ is a nonconstant polynomial},\\
  +\infty, & \text{if $h$ is transcendental entire}.
 \end{cases}
\]
\end{theorem}

The polynomial case of Theorem~\ref{thm:classification}
already follows from Li and Gao~\cite[Theorem~1.1]{LiGao2008},
applied to $f=y+1$ with first derivatives and with both
shared polynomials equal to $1$.
Qi and Yang~\cite[Theorem~1.1]{QiYang2011} also determined
the lower hyper-order in the polynomial case, where the
lower hyper-order is defined by replacing $\limsup$
with $\liminf$ in the definition of $\rho_2$.
For transcendental $h$, Cao~\cite[Theorem~1.2]{Cao2009} proved
infinite hyper-order when $\rho(h)<1/2$ and later included
the endpoint $\rho(h)=1/2$~\cite[Theorem~2.6]{Cao2016}.
Cao~\cite[Theorem~1.3]{Cao2009} also established the
conclusion under additional growth and gap conditions
on the Taylor series of $h$. G.~Zhang and Qi~\cite[Theorem~1.1]{ZhangQi2020}
obtained infinite hyper-order for a particular canonical product
$h$ of order $1/2$.

Y.~Zhang~\cite[Theorem~1.1]{YueyangZhang2026} obtained lower
bounds along certain rays for solutions of $y'=Se^P y+1$, where
$S$ is a nonzero rational function and $P$ is a nonconstant
polynomial. Under the hypotheses of Conjecture~\ref{conj:bruck},
Y.~Zhang~\cite[Theorem~4.1]{YueyangZhang2026} showed that the
exponent $h$ is constant or transcendental entire of finite order.
Theorem~\ref{thm:classification} excludes the latter possibility
for solutions of finite hyper-order by treating arbitrary
transcendental $h$. The following quantitative estimate gives
a common proof of the lower bounds.

\begin{theorem}\label{thm:lower}
There is an absolute constant $\kappa>0$ with the following
property. For every nonconstant entire function $h$, there is a
sequence $r_n\to\infty$, depending only on $h$, such that every
entire solution $y$ of \eqref{eq:ode} satisfies
\begin{equation}\label{eq:lower}
 \log\log M(2r_n,y)\ge\kappa M(r_n,h)
\end{equation}
for all sufficiently large $n$, with the threshold independent of $y$.
\end{theorem}

The proof uses a local inverse of $h$ near points of maximum
modulus. The local approximation we need follows from Wiman--Valiron
theory and Macintyre's refinement~\cite{Macintyre1938,Hayman1974};
we use the formulation in Bergweiler~\cite{Bergweiler2011}.
A short additional growth estimate controls the size of the
derivative of the inverse. In the coordinate $w=h(z)$, equation~\eqref{eq:ode} becomes
$Y'=q(w)(e^wY+1)$, where $q$ is the derivative of the inverse
and varies slowly on a disk of radius comparable to $M(r_n,h)$.

The main step is an integration along three sides of a rectangle
of height $2\pi$ in the $w$-plane. If $c$ is a suitable value
of $q$, the integral on the left vertical side is
$2\pi i c+o(|c|)$. Each horizontal integral is smaller than
$e^{-2}|c|$. The integrating factor is exponentially small at
both right endpoints, so at least one value of the solution must
be large. This argument applies to every solution and requires
only a bounded contour. Figure~\ref{fig:dependencies} records
the main dependencies.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}
\tikzset{
 result/.style={draw,rounded corners=2pt,align=center,
                text width=4.2cm,inner sep=6pt,font=\small},
 flow/.style={-{Latex[length=2mm]},semithick}
}
\node[result] (approx) at (0,0)
 {Local approximation\\Lemma~\ref{lem:monomial}};
\node[result] (inverse) at (0,-1.6)
 {Inverse branches\\Proposition~\ref{prop:inverse}};
\node[result] (contour) at (6,-1.6)
 {Local contour estimate\\Lemma~\ref{lem:local}};
\node[result] (lower) at (3,-3.2)
 {Maximum-modulus lower bound\\Theorem~\ref{thm:lower}};
\node[result] (classification) at (3,-4.8)
 {Hyper-order classification\\Theorem~\ref{thm:classification}};
\node[result] (sharing) at (3,-6.4)
 {Value sharing\\Theorem~\ref{thm:sharing}};
\draw[flow] (approx) -- (inverse);
\draw[flow] (inverse) -- (lower);
\draw[flow] (contour) -- (lower);
\draw[flow] (lower) -- (classification);
\draw[flow] (classification) -- (sharing);
\end{tikzpicture}
\captionof{figure}{The main proof dependencies.}
\label{fig:dependencies}
\end{minipage}
\end{center}

Section~\ref{sec:growth} records the growth comparisons used below.
Section~\ref{sec:local} proves the local contour estimate.
Section~\ref{sec:inverse} constructs the inverse branches and
establishes their quantitative bounds.
Section~\ref{sec:proofs} proves
Theorems~\ref{thm:lower}, \ref{thm:classification}, and
\ref{thm:sharing}.

\subsection*{Formalization}

Theorem~\ref{thm:sharing} has been formalized in Lean~4 using Mathlib.
The formalization covers all finite shared values, including zero,
and verifies that the formal definitions of CM sharing and hyper-order
agree with their classical counterparts.
The main theorem, \texttt{Bruck.bruck\_conjecture}, is proved without
\texttt{sorry} or additional axioms beyond Lean's standard logical axioms.
The source code and verification instructions are available at
\url{https://github.com/QuanyuTang/bruck-conjecture-formalization}.

\subsection*{Statement on AI usage}

The authors acknowledge the use of AI tools for exploratory discussions and language refinement during the preparation of this work. ChatGPT assisted in developing certain technical arguments in the proof of the main theorem. OpenAI's Codex assisted with the Lean~4 formalization of the main theorem.

\section{Preliminary growth estimates}\label{sec:growth}

We recall a few standard facts about entire functions; see
Hayman~\cite{Hayman1964}. For every entire function $u$,
the Poisson inequality for the subharmonic function
$\log^+|u|$ gives
\begin{equation}\label{eq:TM}
 T(r,u)\le\log^+M(r,u)\le3T(2r,u).
\end{equation}
Indeed, the Poisson kernel for the disk of radius $2r$, evaluated
at a point of modulus at most $r$, is bounded above by $3$.
For nonconstant $u$, comparison at $r$ and $2r$ in
\eqref{eq:TM} yields
\begin{equation}\label{eq:hyperM}
 \rho_2(u)=\limsup_{r\to\infty}
             \frac{\log\log\log M(r,u)}{\log r}.
\end{equation}
If $\alpha\ne0$ and $\beta$ are constants, the elementary
inequalities in both directions between $u$ and $\alpha u+\beta$
give $T(r,\alpha u+\beta)=T(r,u)+O(1)$. Thus hyper-order is
unchanged by these affine transformations.

We will also use the identity
\begin{equation}\label{eq:exporder}
 \rho_2(e^v)=\rho(v)
\end{equation}
for every nonconstant entire function $v$.
To verify it, first note that $T(r,e^v)\le M(r,v)$.
The Poisson inequality for $\re v$ and the
Borel--Carath\'eodory inequality give
\begin{equation}\label{eq:BC}
 M(r,v)\le
 2\max_{|z|\le2r}\re v(z)+3|v(0)|
 \le6T(4r,e^v)+3|v(0)|.
\end{equation}
Taking logarithms in these two bounds proves \eqref{eq:exporder}.

Finally, a zero-free entire function of finite order is the
exponential of a polynomial. This is the zero-free case of
Hadamard factorization, and it also follows directly from
\eqref{eq:BC}. Write the function as $e^v$ with $v$ entire.
Finite order gives $\log^+M(r,e^v)\le r^K$ for some $K>0$
and all sufficiently large $r$. Equations~\eqref{eq:TM}
and~\eqref{eq:BC} imply $M(r,v)=O(r^K)$.
Cauchy's coefficient estimates then show that $v$ is a polynomial.

\section{A uniform contour estimate}\label{sec:local}

For $w_0\in\C$ and $s>0$, write
$D(w_0,s)=\{w\in\C:|w-w_0|<s\}$.
The following estimate is the main analytic step.

\begin{lemma}\label{lem:local}
Fix $\delta,C,K>0$. There are $\varepsilon>0$, depending only
on $\delta,C$, and $R_0>0$, depending only on $\delta,C,K$,
such that the following holds.
Let $R\ge R_0$, and let $q$ be holomorphic and zero-free on
$D=D(-iR,\delta R)$. Suppose that
\begin{equation}\label{eq:qhyp}
 \left|\frac{q'(w)}{q(w)}\right|\le\frac{C}{R}
       \quad(w\in D),\qquad
 R^{-K}\le|q(-iR)|\le R^K.
\end{equation}
There are points $w_0,w_1\in D$, depending only on $q$ and $R$,
such that every holomorphic solution of
\begin{equation}\label{eq:localode}
 Y'=q(w)(e^wY+1)
\end{equation}
on $D$ satisfies
\[
 \log\log\max\{|Y(w_0)|,|Y(w_1)|\}\ge\frac{\varepsilon R}{2}.
\]
\end{lemma}

\begin{proof}
Put $c=q(-iR)$. Choose $b\in\mathbb R$ such that
\[
 |b+R|\le\pi,\qquad ce^{ib}=|c|.
\]
Fix
\[
 0<\varepsilon<
 \min\left\{\frac{\delta}{4},\frac{1}{100(C+1)}\right\},
 \qquad
 x=\log\frac{4}{|c|},\qquad X=\varepsilon R.
\]
By \eqref{eq:qhyp}, $x=O(\log R)$.
For sufficiently large $R$, we have $x<X$, and the closed
rectangle
\[
 \mathcal R=\{u+iv:x\le u\le X,\ b\le v\le b+2\pi\}
\]
lies in $D$. Denote its left vertices by
$\xi_j=x+i(b+2\pi j)$ and its right vertices by
$w_j=X+i(b+2\pi j)$, where $j=0,1$.
Let $V$ be the upward segment from $\xi_0$ to $\xi_1$.
The contour used below is shown in Figure~\ref{fig:rectangle}.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}
\tikzset{patharrow/.style={-{Latex[length=2mm]},semithick}}
\coordinate (p0) at (0,0);
\coordinate (p1) at (0,2);
\coordinate (w0) at (7,0);
\coordinate (w1) at (7,2);
\draw[patharrow] (w0) -- (p0);
\draw[patharrow] (p0) -- (p1);
\draw[patharrow] (p1) -- (w1);
\draw[densely dashed] (w0) -- (w1);
\fill (p0) circle (1.5pt);
\fill (p1) circle (1.5pt);
\fill (w0) circle (1.5pt);
\fill (w1) circle (1.5pt);
\node[below left] at (p0) {$\xi_0=x+ib$};
\node[above left] at (p1) {$\xi_1=x+i(b+2\pi)$};
\node[below right] at (w0) {$w_0=X+ib$};
\node[above right] at (w1) {$w_1=X+i(b+2\pi)$};
\node[left] at (0,1) {$V$};
\node at (3.5,1) {$\mathcal R\subset D(-iR,\delta R)$};
\end{tikzpicture}
\captionof{figure}{Integration from $w_0$ to $w_1$ along the three solid
sides. The right vertical side is not part of the contour.
The drawing is not to scale.}
\label{fig:rectangle}
\end{minipage}
\end{center}

Since $q$ has a holomorphic logarithm on $D$, integration of
$q'/q$ along straight segments starting at $-iR$ gives
\begin{equation}\label{eq:qrect}
 |q(w)/c-1|<\frac{1}{10},\qquad |q(w)|\le2|c|
       \quad(w\in\mathcal R)
\end{equation}
for all sufficiently large $R$.
The distance from $-iR$ to any point of $V$ is $O(\log R)$,
so the same argument gives the sharper bound
\begin{equation}\label{eq:qvertical}
 \eta_R:=\sup_{w\in V}|q(w)/c-1|
       =O(\log R/R).
\end{equation}
All constants and thresholds in this proof are independent of $Y$.

Let $S$ be the holomorphic primitive on $D$ specified by
$S'=qe^w$ and $S(\xi_0)=4$.
Since $ce^{\xi_0}=4$, we have, for $w\in V$,
\[
 S(w)-ce^w=\int_{\xi_0}^w e^\zeta(q(\zeta)-c)\dd\zeta.
\]
Using $|c|e^x=4$ and the length $2\pi$ of $V$, we obtain
\begin{equation}\label{eq:Svertical}
 \sup_{w\in V}|S(w)-ce^w|\le8\pi\eta_R.
\end{equation}
On this segment, \eqref{eq:qvertical} and
\eqref{eq:Svertical} imply
\begin{equation}\label{eq:vertical}
 \int_V e^{-S(w)}q(w)\dd w
 =c\int_V e^{-ce^w}\dd w+O(|c|\eta_R)
 =2\pi i c+o(|c|).
\end{equation}
For the last equality, expand $e^{-ce^w}$ in its uniformly
convergent exponential series on $V$. Its constant term
integrates to $2\pi i$, whereas every term involving $e^{mw}$
with $m\ge1$ has integral zero. The period identity for the model
integrand also appears in Y.~Zhang~\cite[Eq.~(1.7)]{YueyangZhang2026}.

For $v=b$ or $v=b+2\pi$, equation~\eqref{eq:qrect} gives
\[
 \re\bigl(e^{u+iv}q(u+iv)\bigr)\ge\frac{9}{10}|c|e^u.
\]
At both left endpoints,
$\re S(\xi_j)\ge4-8\pi\eta_R$, by \eqref{eq:Svertical}.
Integration along the horizontal sides therefore gives
\[
 \re S(u+iv)\ge
 4-8\pi\eta_R+\frac{9}{10}|c|(e^u-e^x)
 =\frac{9}{10}|c|e^u+\frac25-8\pi\eta_R.
\]
In particular, for all sufficiently large $R$,
\begin{equation}\label{eq:Spositive}
 \re S(u+iv)\ge\frac12|c|e^u
       \quad(x\le u\le X,\ v=b,b+2\pi).
\end{equation}
Each horizontal integral is consequently bounded by
\begin{align}
 \left|\int_{x+iv}^{X+iv}e^{-S(w)}q(w)\dd w\right|
 &\le2|c|\int_x^X e^{-|c|e^u/2}\dd u \notag\\
 &\le2|c|\int_2^\infty\frac{e^{-s}}{s}\dd s
 \le e^{-2}|c|.
 \label{eq:horizontal}
\end{align}

Equation~\eqref{eq:localode} gives the exact identity
$(e^{-S}Y)'=e^{-S}q$.
Integrating along the contour of Figure~\ref{fig:rectangle}
and using \eqref{eq:vertical} and \eqref{eq:horizontal}, we find
\[
 |e^{-S(w_1)}Y(w_1)-e^{-S(w_0)}Y(w_0)|
 \ge(2\pi-2e^{-2}-o(1))|c|
 \ge\pi|c|.
\]
At least one of the two weighted endpoint values has modulus
at least $\pi|c|/2$. Since
$\re S(w_j)\ge |c|e^{\varepsilon R}/2$ by \eqref{eq:Spositive},
\[
 \max_{j=0,1}|Y(w_j)|
 \ge\frac{\pi}{2}|c|
       \exp\left(\frac12|c|e^{\varepsilon R}\right).
\]
The bounds $R^{-K}\le|c|\le R^K$ now give
\[
 \log\log\max_{j=0,1}|Y(w_j)|
 \ge\varepsilon R-K\log R-O(1)
 \ge\frac{\varepsilon R}{2}
\]
for sufficiently large $R$.
\end{proof}

\section{Local inverse branches}\label{sec:inverse}

We first record the precise consequence of classical local
growth theory that we need. In the sequential estimates below,
$o(1)$ denotes a quantity tending to zero as $n\to\infty$,
uniformly on the specified sets.

\begin{lemma}\label{lem:monomial}
Let $h$ be a nonconstant entire function. There are points $z_n$,
radii $r_n=|z_n|\to\infty$, and positive numbers $\nu_n$ such that
\begin{equation}\label{eq:monomialdata}
 R_n:=|h(z_n)|=M(r_n,h),\qquad
 \frac12\le\nu_n\le2(\log R_n)^2,
\end{equation}
and
\begin{equation}\label{eq:monomial}
 \frac{h(z_ne^{\zeta/\nu_n})}{h(z_n)e^\zeta}
       \longrightarrow1
       \quad\text{uniformly for }|\zeta|\le10.
\end{equation}
\end{lemma}

\begin{proof}
If $h$ is a polynomial of degree $d\ge1$, take $\nu_n=d$
and any sequence $r_n\to\infty$, with $z_n$ a point of maximum
modulus on $|z|=r_n$. The leading term of $h$ proves
\eqref{eq:monomial} uniformly for bounded $\zeta$, and
\eqref{eq:monomialdata} holds after omitting finitely many terms.

Suppose that $h$ is transcendental.
Put $\Phi(t)=\log M(e^t,h)$ and
$\alpha(r)=\Phi'_+(\log r)$, where $\Phi'_+$ is the right
derivative. The three-circles theorem makes $\Phi$ convex.
Cauchy's coefficient estimates imply
$\Phi(t)/t\to\infty$, so $\alpha(r)\to\infty$.

Bergweiler's theorem~\cite[Theorem~1.1 and Remark~1]{Bergweiler2011},
with $\psi(s)=s^{3/2}$, gives a set $E_1$ of finite logarithmic
measure such that, if $r\notin E_1$ and
$|z_r|=r$, $|h(z_r)|=M(r,h)$, then
\begin{equation}\label{eq:classical}
 h(z)=(1+o(1))h(z_r)
        \left(\frac{z}{z_r}\right)^{\alpha(r)}
 \quad\text{uniformly for }
 |z-z_r|\le\frac{r}{\alpha(r)^{3/4}}.
\end{equation}
The power uses the local logarithm of $z/z_r$ which is zero
at $z=z_r$. Finite logarithmic measure means
$\int_{E_1\cap[1,\infty)}\dd r/r<\infty$.

We also need a bound on $\alpha(r)$ in terms of $M(r,h)$.
Choose $r_0>1$ with $\log M(r_0,h)>0$, and let
\[
 E_2=\{r\ge r_0:\alpha(r)>(\log M(r,h))^2\}.
\]
Convexity gives local absolute continuity of $\Phi$, and hence
\[
 \int_{E_2}\frac{\dd r}{r}
 \le\int_{r_0}^{\infty}
       \frac{\alpha(r)}{(\log M(r,h))^2}\frac{\dd r}{r}
 =\frac{1}{\log M(r_0,h)}<\infty.
\]
This is also the elementary growth estimate in
\cite[Remark~1]{Bergweiler2011}.

Choose $r_n\to\infty$ outside $E_1\cup E_2$, choose $z_n$
as above, and set $\nu_n=\alpha(r_n)$.
Then \eqref{eq:monomialdata} holds for large $n$.
For $|\zeta|\le10$,
\[
 |z_ne^{\zeta/\nu_n}-z_n|
 \le \frac{10r_n}{\nu_n}e^{10/\nu_n}
 \le \frac{20r_n}{\nu_n}
 <\frac{r_n}{\nu_n^{3/4}}
\]
eventually. Since $\nu_n\to\infty$, the local logarithm satisfies
$\log(e^{\zeta/\nu_n})=\zeta/\nu_n$ on this set.
Substitution in \eqref{eq:classical} proves \eqref{eq:monomial}.
\end{proof}

The next proposition converts this approximation into an inverse
branch with the bounds required by Lemma~\ref{lem:local}.

\begin{proposition}\label{prop:inverse}
For every nonconstant entire function $h$, there are radii
$r_n\to\infty$, with $R_n=M(r_n,h)$, and holomorphic maps
\[
 \chi_n:D(-iR_n,R_n/10)\longrightarrow D(0,2r_n)
\]
such that $h\circ\chi_n(w)=w$.
For all sufficiently large $n$, the derivatives $q_n=\chi_n'$
are zero-free and satisfy
\begin{equation}\label{eq:inversebounds}
 \left|\frac{q_n'(w)}{q_n(w)}\right|\le\frac{10}{R_n}
       \quad\bigl(w\in D(-iR_n,R_n/10)\bigr),\qquad
 R_n^{-2}\le|q_n(-iR_n)|\le R_n^2.
\end{equation}
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:monomial} and suppress the index $n$.
Write $z_0=z_n$, $r=r_n$, $\nu=\nu_n$, $h_0=h(z_0)$,
and $R=|h_0|$. By \eqref{eq:monomial}, the functions
\[
 J(\zeta)=\log\frac{h(z_0e^{\zeta/\nu})}{h_0e^\zeta},
 \qquad A(\zeta)=\zeta+J(\zeta)
\]
are well defined on $D(0,10)$ for all sufficiently large
indices, using the logarithm near $1$.
Moreover, $J=o(1)$ uniformly there.
Cauchy's estimates give $J',J''=o(1)$ on $D(0,9)$.
In particular, $|A'-1|<1/2$ on that disk eventually.
Integration along a straight segment shows that
\[
 |A(\zeta_1)-A(\zeta_2)-(\zeta_1-\zeta_2)|
 \le\frac12|\zeta_1-\zeta_2|,
\]
so $A$ is injective on $D(0,9)$.
Rouch\'e's theorem on $|\zeta|=9$ shows that its image
contains $D(0,8)$.
Let $B$ be the inverse on $D(0,8)$.
The identity $A(B(\lambda))=\lambda$ gives
\begin{equation}\label{eq:inverseclose}
 B(\lambda)=\lambda-J(B(\lambda))
           =\lambda+o(1)\qquad(|\lambda|<8),
\end{equation}
uniformly.

Choose $\Delta\in[-\pi,\pi]$ such that $h_0e^{i\Delta}=-iR$.
For $w\in D(-iR,R/10)$, define
\[
 \Lambda(w)=i\Delta+\log\frac{w}{-iR},
 \qquad
 \chi(w)=z_0\exp\left(\frac{B(\Lambda(w))}{\nu}\right),
\]
where the logarithm is the branch satisfying $\log 1=0$
on $D(1,1/10)$. Its power series gives
$|\Lambda(w)|\le\pi-\log(9/10)<5$.
Thus the definition is valid, and
\[
 h(\chi(w))
 =h_0e^{A(B(\Lambda(w)))}
 =h_0e^{\Lambda(w)}=w.
\]
Furthermore, by \eqref{eq:inverseclose},
\[
 \re B(\Lambda(w))
 =\log|w/(-iR)|+o(1)
 \le\log(11/10)+o(1).
\]
Since $\nu\ge1/2$, we have $|\chi(w)|<2r$ for all
sufficiently large indices. This estimate uses no assumption
that $\nu\to\infty$.

Put $\zeta=B(\Lambda(w))$ and $q=\chi'$.
Differentiation gives the exact identities
\begin{equation}\label{eq:qformula}
 q(w)=\frac{\chi(w)}{\nu wA'(\zeta)}
\end{equation}
and
\begin{equation}\label{eq:logqformula}
 \frac{q'(w)}{q(w)}
 =\frac{1}{\nu wA'(\zeta)}-\frac1w
       -\frac{A''(\zeta)}{w(A'(\zeta))^2}.
\end{equation}
The first identity shows that $q$ has no zeros.
For large indices, $|\zeta|<6$, $|A'(\zeta)|\ge1/2$,
$|A''(\zeta)|\le1$, $\nu\ge1/2$, and $|w|\ge9R/10$.
Equation~\eqref{eq:logqformula} therefore gives
$|q'/q|\le10/R$.

At $w=-iR$, equation~\eqref{eq:inverseclose} gives
$\re B(i\Delta)=o(1)$. Thus \eqref{eq:qformula} yields
\[
 |q(-iR)|=(1+o(1))\frac{r}{\nu R}.
\]
Using $r\ge1$ and the upper bound on $\nu$ in
\eqref{eq:monomialdata}, we obtain
\[
 |q(-iR)|\ge\frac{1}{4R(\log R)^2}\ge R^{-2}
\]
eventually. Write
\[
 h(z)=\sum_{m=0}^{\infty}h_m z^m.
\]
Since $h$ is nonconstant, we may choose
a nonzero coefficient $h_m$ with $m\ge1$.
Cauchy's estimate gives $R\ge|h_m|r^m$, so $r/R$ is bounded
for $r\ge1$. The lower bound $\nu\ge1/2$ then gives
$|q(-iR)|\le4r/R\le R^2$ eventually.
This proves \eqref{eq:inversebounds}.
\end{proof}

The factor $1/w$ in each term of \eqref{eq:logqformula}
is useful here. It supplies the bound of order $1/R$
without requiring a rate for the $o(1)$ error in
\eqref{eq:monomial}. The estimate of order $\log R/R$
on the vertical segment in Lemma~\ref{lem:local} follows
from this logarithmic derivative bound.

\section{Proofs of the main theorems}\label{sec:proofs}

We first prove the maximum-modulus estimate of
Theorem~\ref{thm:lower}.

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Take the maps $\chi_n$ from Proposition~\ref{prop:inverse}
and put $Y_n=y\circ\chi_n$. Since $h\circ\chi_n(w)=w$,
the chain rule and \eqref{eq:ode} give
\[
 Y_n'=q_n(w)(e^wY_n+1).
\]
By \eqref{eq:inversebounds}, Lemma~\ref{lem:local} applies
with $\delta=1/10$, $C=10$, and $K=2$.
Its two endpoint values are values of $y$ at points of
modulus less than $2r_n$.
The maximum-modulus principle gives \eqref{eq:lower},
with $\kappa=\varepsilon/2$.
The parameters in the local lemma are absolute, and the inverse
branches depend only on $h$. Both $\kappa$ and the threshold
are therefore independent of the solution $y$.
\end{proof}

We next prove Theorem~\ref{thm:classification}.

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
Suppose first that $h$ is transcendental.
For each nonzero coefficient $h_m$ in the Taylor
expansion of $h$,
Cauchy's estimate gives $M(r,h)\ge|h_m|r^m$.
Such indices $m$ are arbitrarily large, and hence
\[
 \frac{\log M(r,h)}{\log r}\longrightarrow+\infty.
\]
Taking one further logarithm in \eqref{eq:lower} yields
\[
 \log\log\log M(2r_n,y)
 \ge\log\kappa+\log M(r_n,h).
\]
Divide by $\log(2r_n)$ and use \eqref{eq:hyperM}.
It follows that $\rho_2(y)=+\infty$.

If $h$ is a polynomial of degree $d\ge1$, then
$M(r,h)\asymp r^d$, meaning that it is bounded above and below
by positive constant multiples of $r^d$ for all large $r$.
The same argument gives $\rho_2(y)\ge d$.
For the reverse inequality, integrate \eqref{eq:ode}
along each radial segment and apply Gronwall's inequality:
\[
 M(r,y)\le(|y(0)|+r)\exp\{rM(r,e^h)\}.
\]
For some constant $C_1>0$ and all sufficiently large $r$,
$M(r,e^h)\le\exp(C_1r^d)$, so
\[
 \log M(r,y)
 \le\log(|y(0)|+r)+r\exp(C_1r^d).
\]
Taking two more logarithms and using \eqref{eq:hyperM}
gives $\rho_2(y)\le d$.

Finally, if $e^h=\lambda\ne0$ is constant, then
$y(z)=Ce^{\lambda z}-1/\lambda$.
The nonconstant solutions have $C\ne0$ and hyper-order zero.
\end{proof}

We finish with Theorem~\ref{thm:sharing}.

\begin{proof}[Proof of Theorem~\ref{thm:sharing}]
By the sharing assumption,
\[
 Q(z)=\frac{f'(z)-a}{f(z)-a}
\]
extends to a zero-free entire function. At a common zero,
removability and the nonzero extended value follow from equality
of the multiplicities. Neither numerator nor denominator is
identically zero, by the definition of sharing.
Since $\C$ is simply connected, $Q=e^h$ for some entire $h$.

If $a\ne0$, put $y=(f-a)/a$. Then $y$ is nonconstant entire,
satisfies \eqref{eq:ode}, and has the same hyper-order as $f$.
Theorem~\ref{thm:classification} forces $h$ to be constant.
Thus $f'-a=c(f-a)$ with $c=e^h\ne0$.

For completeness, we include the classical argument for $a=0$.
If $f$ had a zero of multiplicity $m\ge1$, then $f'$ would
have multiplicity $m-1$ there, contradicting the sharing
assumption. Hence both $f$ and $f'$ are zero-free.
Write $f=e^g$ with $g$ nonconstant entire.
Then $g'$ is zero-free, and \eqref{eq:exporder} gives
$\rho(g)=\rho_2(f)<\infty$.
If $g'$ is constant, it is nonzero and $f'=g'f$ proves the claim.
We may therefore assume that $g'$ is nonconstant.
Cauchy's derivative estimate shows that $g'$ has finite order.
The factorization recalled in Section~\ref{sec:growth}
therefore gives $g'=e^P$ for a polynomial $P$.

If $\deg P=d\ge1$, then $\rho(g')=d$.
The estimates
\[
 M(r,g')\le\frac{M(2r,g)}r,\qquad
 M(r,g)\le|g(0)|+rM(r,g')
\]
give $\rho(g)=\rho(g')=d$.
This contradicts $\rho_2(f)\notin\N$.
Thus $P$ is constant, and $f'=cf$ with $c=e^P\ne0$.
\end{proof}

Solving the equation in Theorem~\ref{thm:sharing} gives
\[
 f(z)=Ce^{cz}+a-\frac{a}{c},\qquad Cc\ne0.
\]
The excluded hyper-orders can all occur.
Indeed, if $H$ is the entire primitive of $e^h$ with $H(0)=0$,
then all solutions of \eqref{eq:ode} are
\[
 y(z)=e^{H(z)}
 \left(C+\int_0^z e^{-H(\zeta)}\dd\zeta\right).
\]
The integral is path independent. For nonconstant $h$ these
solutions are nonconstant, and $f=1+y$ shares $1$ CM with
$f'$ while $(f'-1)/(f-1)=e^h$ is nonconstant.
Taking $h(z)=z^d$ for $d\in\N$, or $h(z)=e^z$,
recovers the positive-integer and infinite hyper-orders
appearing in Br\"uck's examples~\cite{Bruck1996}.

\end{document}